%% file: main.tex
\documentclass[11pt,a4paper]{article}
\input{estilo.tex}

\newcommand{\ResearchAdrian}{Adrián Castro Puertas}
\ResearchSetup{Weighted tree partitions with one edge restored}{\ResearchAdrian}{Weighted tree partitions}{Graph algorithms}{Preprint}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\cuts}{\mathcal{C}}
\newcommand{\score}{(N,R)}
\begin{document}
\ResearchOpening
\begin{abstract}
Cut $k$ edges of a vertex-weighted tree. Component weights must
be at most $A$ after cutting and at most $B$ when zero or one
cut edge is restored. We give a polynomial-time decision algorithm
for nonnegative rational weights encoded in binary. At a rooted subproblem with
$e$ edges, a single set of at most $1+ek$ values suffices for the
largest weight adjacent to the root component across all cut counts
through $k$. We characterize when one partial partition can replace
another at the same cut count in every marked extension. For a family
of height-two trees, adding leaves can force any of linearly many
distinct internal score pairs at a single cut count, even when all
cuts may be relocated. An irrigation
example shows what an optimality certificate adds when a simple
exchange already attains the best value after a lost reading.
\end{abstract}
\input{problem.tex}
\input{algorithm.tex}
\input{replacement.tex}
\input{necessity.tex}
\input{example.tex}
\input{checks.tex}
\clearpage

\input{references.tex}
\end{document}

%% file: estilo.tex
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}

%% file: problem.tex
\section{How large a region can one loss create?}\label{sec:question}

A path is split into four consecutive pieces of weights $4,4,1,1$.
Restoring the edge between the first two pieces gives weight eight.
In the order $4,1,4,1$ every adjacent pair sums to five. Both lists
have the same multiset of weights. What matters is which pieces can join.

One interpretation is a search after a single abnormal withdrawal has
been reported. A meter on a branch tells us whether the event lies
below it. With one reading missing we know which boundary has
disappeared. The weight of a region can then count the demand points
still to inspect. This interpretation needs an accurate binary test.
Section~\ref{sec:water} examines that assumption on a network with
loops and several supplies.

Let $T=(V,E)$ be a tree on $n\ge1$ vertices with weights $w_v\ge0$,
total weight $W$, and $w(C)=\sum_{v\in C}w_v$. Choose a set
$F\subseteq E$ of $k$ distinct edges, $0\le k<n$. Write $\cuts(F)$
for the components of $T-F$ and define
\begin{equation}\label{eq:objectives}
 N(F)=\max_{C\in\cuts(F)} w(C),\qquad
 R(F)=\max_{\substack{H\subseteq F\\ |H|\le1}} N(F\setminus H).
\end{equation}
We ask whether $N(F)\le A$ and $R(F)\le B$ for given nonnegative
caps. We also seek all \emph{efficient} pairs $\score$ at fixed $k$.
A pair is efficient if no attainable pair is at most as large in both
coordinates and smaller in at least one. All cuts cost one. Forbidden
edges can first be contracted, adding endpoint weights.

\paragraph{Results.}
Our decision algorithm uses $O(n^2(k+1)^2\log(2n))$ additions,
comparisons and elementary bookkeeping operations. The central step
is to bound the number of possible neighbour weights shared by
different cut counts (Theorem~\ref{thm:support}). This gives polynomial
delay for reporting efficient pairs even when $W$ is large.
Theorem~\ref{thm:substitution} characterizes replacement for fixed
extensions. Corollary~\ref{cor:minimal} gives the smallest number of
representatives. Theorem~\ref{thm:force} forces distinct internal
score pairs even when cuts may move between the tree and its extension.

In the individual branch model for the Balerma benchmark, the two
efficient score pairs with ten meters are $(249,313)$ and $(261,278)$.
Accepting twelve more candidates in normal operation can therefore
remove 35 from the worst list after a loss. A single exchange from
a greedy solution already achieves the second pair. The mathematical
gain is to exclude every better compromise.

\subsection{Components and readings}\label{sec:bits}

Wood et al.~\cite[\S2.1]{wood} identify the largest indistinguishable
population in a rooted tree with the heaviest component left by
cutting the sensor edges. Reversing their single-sink tree gives
the same tests with a single source. We require one design to
work across all one-edge losses. On a path of four unit vertices,
a cap of two needs one cut normally and all three with this guarantee.

For a root of $T$, test whether $v$ is below each $e\in F$.
Two signatures differ in $|F\cap P(u,v)|$ bits, where $P(u,v)$
is the path between the locations. The common part of their root
paths cancels. The same holds after deleting any known coordinate.
Thus the classes are components restricted to candidate vertices.
Several candidates may share a vertex. A zero-weight block can
still separate two positive blocks. A cut models information,
without closing a pipe.

Contract the components of $T-F$ and write $C\sim D$ for adjacency
in the quotient tree. Restoring a cut joins precisely its two
incident components. Hence
\begin{equation}\label{eq:adjacent}
 R(F)=\max\bigl(\{N(F)\}\cup
      \{w(C)+w(D):C\sim D\}\bigr).
\end{equation}
For $k>0$ any restoration leaves a maximum at least $N(F)$.
For $k=0$ both scores equal $W$. Rerooting can reverse bits
without changing any class. Adding cuts cannot increase either
score, since after a loss at most one original test is absent.
Thus at most $k$ and exactly $k$ give the same efficient pairs
when $k$ edges are available.

\subsection{What can be obtained by shifting cuts?}\label{sec:prior}

Kundu and Misra~\cite[Lemmas 1--2]{km} minimize the number of cuts
in linear time for one weight cap on positive-weight trees.
Becker, Schach and Perl~\cite[Theorem 1]{bsp} minimize $N$ for a
given positive number of cuts. The interval partition of Ito et
al.~\cite[Theorem 1]{ito} with interval $[0,A]$ and $k+1$ parts also
handles the normal condition for nonnegative integers. This settles
both caps if $B\ge2A$. For smaller $B$, requiring weight at most
$B/2$ in each part can be wasteful. The consecutive weights $3,1,3$
work at $(A,B)=(3,4)$.

Could one simply score every partition visited by the min--max
shifting algorithm~\cite[p.~60]{bsp} using $R$? On a path of seven
unit vertices with two cuts, the weights $(a,b,c)$ give
$R=7-\min(a,c)$. Only $(3,1,3)$ meets the above caps. Start at
either end, writing zero for the empty part between coincident cuts.
A shift moves one vertex from a heaviest non-root part to its
predecessor. There are no side shifts on a path. The first four
positions are
\[
  (1,0,6)\ \longrightarrow\ (1,1,5)\ \longrightarrow\
  (1,2,4)\ \longrightarrow\ (1,3,3).
\]
The two possible choices at the tie give the following endings.
\[
 \begin{aligned}
  (2,2,3)&\ \longrightarrow\ (2,3,2)\ \longrightarrow\ (3,2,2),\\
  (1,4,2)&\ \longrightarrow\ (2,3,2)\ \longrightarrow\ (3,2,2).
 \end{aligned}
\]
The root part is then heaviest and the algorithm stops. The best
normal score of three is attained. The least $R$ visited is five,
one more than the optimum.

More generally, Becker and Perl~\cite[Theorem 4.1]{bp83} allow
invariant weights. Once a subtree is fixed, its weight is independent
of the other components~\cite[p.~103 and Lemma 4.2]{bp83}.
Their survey~\cite[pp.~15--16, 24--28]{bp95} also describes
diameter and constrained variants. The size and height restrictions
of Agasi, Becker and Perl~\cite{abp} apply to individual components.

\clearpage
\subsection{Information at a boundary}\label{sec:boundary}

On a path of eight unit vertices, consider the three partitions
below. Each box gives a block weight. The last row joins the left
half of the first row to the right half of the second. The two
highlighted blocks then touch.

\begin{center}
\begingroup
\setlength{\unitlength}{1pt}
\small
\newcommand{\partbox}[4]{\put(#1,#2){\framebox(#3,17){#4}}}
\newcommand{\heavy}{\textcolor{teal}{\textbf{3}}}
\newcommand{\pathrow}[3]{\put(0,#1){\makebox(45,17)[l]{#2}}%
  \put(298,#1){\makebox(22,17){3}}\put(326,#1){\makebox(22,17){#3}}}
\begin{picture}(348,83)
  \put(0,66){\makebox(45,17)[l]{Vertex}}
  \put(298,66){\makebox(22,17){$N$}}\put(326,66){\makebox(22,17){$R$}}
  \put(52,66){\makebox(28,17){1}}\put(80,66){\makebox(28,17){2}}
  \put(108,66){\makebox(28,17){3}}\put(136,66){\makebox(28,17){4}}
  \put(164,66){\makebox(28,17){5}}\put(192,66){\makebox(28,17){6}}
  \put(220,66){\makebox(28,17){7}}\put(248,66){\makebox(28,17){8}}
  \pathrow{45}{First}{4}
  \partbox{52}{45}{28}{1}\partbox{80}{45}{84}{\heavy}
  \partbox{164}{45}{28}{1}\partbox{192}{45}{84}{3}
  \pathrow{23}{Second}{4}
  \partbox{52}{23}{84}{3}\partbox{136}{23}{28}{1}
  \partbox{164}{23}{84}{\heavy}\partbox{248}{23}{28}{1}
  \pathrow{1}{Splice}{\textbf{6}}
  \partbox{52}{1}{28}{1}\partbox{80}{1}{84}{\heavy}
  \partbox{164}{1}{84}{\heavy}\partbox{248}{1}{28}{1}
\end{picture}
\endgroup
\end{center}

The first two rows meet $(A,B)=(3,4)$. Each interval of the last
row occurs in the same position in a passing row. Restoring the
cut between vertices four and five in the last row gives six.
Hence a conjunction of independent block tests cannot express both
caps. Even the set of minimizers of $R$ cannot be reproduced by a
min--max cost on these same blocks. Two disjoint adjacent pairs
cover the path, so four is optimal. If both passing rows minimized
a maximum of individual costs, every block of the last row would
also meet the optimum threshold.

This rules out a direct substitution of a cost per part, as used
with assigned sinks by Mamada et al.~\cite{mamada}. It leaves open
a different shifting rule or a transformation with extra states.
Perl and Snir~\cite{ps} and Buchin and Selbach~\cite[Theorem 7]{bs}
bound sums of fixed boundary capacities. In our setting, keep a cut in place but
move the next one. This can change the weight across the first
boundary without changing either of its endpoints.

Kov\'acs and Kis~\cite[\S3]{kk} already combine Pareto lists indexed
by quotient height, number of parts and root-component weight.
Their dominance argument is a close precedent. Even after checking
the two bounds internally, identifying ties on those three quantities
would lose information. On a seven-vertex unit path rooted at an end,
both $(1,3,1,2)$ and $(1,1,3,2)$ pass at $(3,5)$. They have height
three, four parts and root weight one. Attaching weight two to the root
by an uncut edge gives a largest adjacent sum of six in the first
case and five in the second.

Safe-set algorithms also track adjacent components.
Ehard and Rautenbach~\cite[proof of Theorem 2]{er} record a bound
on an outside neighbour at a given inside weight. Belmonte et al.~\cite[Theorem 14]{bel} use adjacent extrema and differences. Alternately
colouring the quotient tree represents our blocks by monochromatic
components, but the safe-set comparison allows the outside weight to
rise with the inside weight. Here its allowance $B-x$ decreases with
inside weight $x$. Using $B-x$ as a weight would double-count
$B$ when two blocks join.

\paragraph{Measurement loss.}
Jung and Kim~\cite[\S2.2]{jk} already evaluate single-meter failures.
Their robustness criterion uses the variation in detection probability
when each meter in turn is lost. We bound the largest remaining
group of candidates.
Shiddiqi et al.~\cite[\S3.5]{sh} give three junctions with identical
flow signatures after one reading disappears. For perfect identification
one identified erasure requires two separating tests per pair. One unknown wrong
symbol requires three~\cite[Proposition 3.2]{abbas}. Minimizing the number
of unresolved pairs can favour a larger worst group. On a unit
path, $(5,5,1,1)$ leaves 20 pairs unresolved against 18 for
$(6,2,2,2)$, but its largest group has size five instead of six.

%% file: algorithm.tex
\clearpage
\section{A finite set of neighbour weights}\label{sec:algorithm}

Start with one-vertex rooted trees. A join connects two roots by
a new edge and retains the left root. Every rooted tree has such an
expression, obtained by attaching completed child subtrees one at a
time. In a partial partition only the root component can acquire
new vertices directly. Call this component \emph{open}. For a partition
meeting both caps internally, record its cut count $i$ and
\[
  x=w(\text{open component}),\qquad
  y=\max\bigl(\{0\}\cup\{w(C): C\text{ is adjacent to it}\}\bigr).
\]
Its largest possible root weight after at most one restoration is
$s=x+y$. The partition is a \emph{witness} for the row $(i,x,y)$.
All tables below use the same fixed caps.

\subsection{Joining and discarding rows}

At a vertex of weight $w$ use $(0,w,0)$ if $w\le\min(A,B)$.
Given rows $(i,x,y)$ and $(j,z,t)$ on the left and right, use
Table~\ref{tab:joins}. Reject counts greater than $k$. For the new
coordinates $x',y'$ require $x'\le A$ and $x'+y'\le B$.

\begin{table}[ht]
\centering
\caption{A join seen from the left root. The last column is the
largest weight that can reach that root with at most one edge restored.}
\label{tab:joins}
\begin{tabular}{@{}lcccc@{}}
\toprule
Joining edge & Cuts & $x'$ & $y'$ & $x'+y'$\\
\midrule
Keep & $i+j$ & $x+z$ & $\max(y,t)$ & $\max(x+y+z,x+z+t)$\\
Cut & $i+j+1$ & $x$ & $\max(y,z)$ & $\max(x+y,x+z)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:join}
The unpruned recurrence gives exactly the feasible rows. At a fixed
count, one row can replace another if both its coordinates are no larger. For a cut
join at given $i,j$, it suffices to use one feasible right row of
minimum $z$.
\end{lemma}

\begin{proof}
Keeping the edge joins the two open components. A restoration can
add a neighbour from either side. Cutting the edge closes the right
component. If the joining edge returns, the right side contributes
its intact $z$. Adding its own neighbour at the same time would
require another restoration. All other components have already passed
their tests. Conversely, restricting a feasible partition to either
side can only shrink components in every internal restoration scenario,
by nonnegativity. This proves the recurrence by induction.

Both updates are nondecreasing in the displayed input coordinates.
A smaller row therefore preserves feasibility in every subsequent
join. When the edge is cut the right coordinate $t$ disappears
entirely. Only $z$ can affect a later test, and decreasing it is safe.
\end{proof}

Apply Pareto pruning~\cite[Theorem 3.3]{sg} at each count after
each join. Keep one witness per nondominated $(x,y)$, minimizing
both coordinates. This preserves feasibility and the least open
weight, but can change the number of solutions.

Counting all possible sums of vertex weights would give a poor
bound for binary inputs. Instead, consider the first join at which
a given $y$ appears. Keeping an edge can only pass on a value already
present. At a cut, it is enough to count the distinct minima
supplied by the right operand.

\clearpage
\begin{theorem}[Common support]\label{thm:support}
In a rooted subexpression with $e$ edges there is a set of at most
$1+ek$ numbers containing every $y$ of every nondominated pair
at each exact count $0,\ldots,k$. In particular no count needs more
than $1+ek$ rows. The bound is independent of the weight magnitudes.
\end{theorem}

\begin{proof}
For each joining edge list the least feasible open weight of its
right operand for each count $0\le j<k$ for which a row exists.
Form the union of these lists in the expression and add zero.

At a leaf the only possible $y$ is zero. On a kept join the new
$y$ is one of the two inherited values. On a cut join, by
Lemma~\ref{lem:join}, it is inherited from the left or belongs to
the new list. Pruning creates no values. Every feasible pair is
weakly dominated by a retained pair of the same count, and every
retained pair is feasible. A nondominated pair of the original
recurrence must therefore survive with its exact coordinates.
There are $e$ lists of length at most $k$. At any fixed $y$ and
count only the smallest $x$ can survive.
\end{proof}

\subsection{Computing the table}\label{sec:sweep}

At each count store rows in increasing $y$. Their $x$ values then
strictly decrease. For a fixed split of the count, a kept join can
be processed by a single sweep through the sorted union of the two
lists of neighbour weights. At each distinct threshold $u$ advance
both lists through $u$. If both have contributed, combine the last
row from each. This minimizes $x+z$ subject to $y,t\le u$.
Any omitted combination is weakly dominated by the one produced at
$u=\max(y,t)$. A cut join uses the last row of the right list and
one scan of the left. Pool the candidates by output count, sort
by $(y',x')$, and after the cap tests retain strict decreases of
$x'$. One pair of pointers and the joining decision suffice to
recover a witness from its two predecessors.

\begin{theorem}[Decision and construction]\label{thm:time}
With $q=k+1$, one can decide all counts through $k$ and recover
a feasible cut set for any feasible count in
$D=O(n^2q^2\log(2n))$ elementary operations and $O(n^2q^2)$
records. The decision problem is polynomial in the binary input
length for nonnegative integers or rationals.
\end{theorem}

\begin{proof}
At a join of operands of orders $a,b$, there are at most
$\min(a,q)\min(b,q)$ count splits across all output counts.
Theorem~\ref{thm:support} bounds the sum of the two input lengths
in a split by $O(q(a+b))$. Both scans and their output fit this bound.
Now
\[
 (a+b)\min(a,q)\min(b,q)\le 2qab,\qquad
 \sum_{\text{joins}}ab=\binom n2 .
\]
For the term containing $a$ use $\min(a,q)\le q$ and
$\min(b,q)\le b$, and symmetrically for the term containing $b$. The identity counts each pair
of vertices at the join where they first share an expression. Thus
there are $O(n^2q^2)$ candidates altogether. Sorting costs at most
an additional factor $O(\log(2n))$ since $q\le n$. Even keeping all
candidate and predecessor records fits the space bound.

Each sum represents disjoint vertex sets and is at most $W$.
For integer weights of at most $b_0$ bits it needs at most
$b_0+\lceil\log_2 n\rceil+1$ bits. Caps can be clipped at $W$
after reading them. Rational inputs can all be scaled by the product
of their denominators, whose bit length is at most the sum of the
denominator lengths. The resulting integer operations and indices
have polynomial bit length. In particular there is no array indexed
by $W$.
\end{proof}

\subsection{From caps to optimal designs}\label{sec:opt}

The smallest feasible count in the final table is the minimum
number of cuts meeting the caps, if one exists within budget.
For a fixed count first minimize $N$, then $R$ subject to that
minimum. After reporting $(a,b)$ repeat under $R<b$. Every remaining
efficient pair must improve the second coordinate strictly. Taking
the least first coordinate and breaking ties on the second therefore
reports precisely the efficient pairs, in increasing order of $N$.
Both tests can use strict or weak upper bounds since discarding a
dominated row remains safe under either convention.

For integer weights, bisection requires $O(\log(W+2))$ decision
calls per reported pair. Alternatively, the comparison principle
of Megiddo~\cite[\S2]{meg} gives an operation bound independent of
the magnitudes. Fix a nonempty feasible range for the other
coordinate and let $\theta$ be the minimum value of the coordinate
being optimized. Simulate the weak-cap decision at $\theta$.
A comparison $c\le\theta$ in a cap test is true exactly when a
decision with strict cap $c$ and the same other restrictions fails.
The computed $c$ is already known when this test is made. Sorting
and adding candidate loads do not otherwise use $\theta$. The
simulation yields a feasible witness whose score is the attained
minimum. Repeating for the second objective costs $O(D^2)$ operations
per output in total, with an ordinary feasibility test for termination.
This is a delay bound. It does not bound the number of outputs by
a polynomial in the binary input length.

\paragraph{Why equal costs matter.}
Bertolazzi et al.~\cite[Theorem 1]{blm} establish hardness on a star.
For the same reduction with a general target, let the positive
integers $d_i$ sum to $S$ and take $0<T\le S$. Give the centre
weight $S$. Leaf $i$ weighs $d_i$ and its edge costs $d_i$.
Set $(A,B)=(2S-T,2S)$ and the price budget to $T$.
All leaves fit. The centre fits precisely when the selected sum is at
least $T$, and the budget requires at most $T$. Thus arbitrary binary
prices already encode subset sum with the restoration cap redundant.

%% file: replacement.tex
\section{Exactly which partial designs can be discarded?}\label{sec:rep}

The smallest open weight can be used when the joining edge is cut.
Using this rule everywhere fails on five vertices. In
Figure~\ref{fig:five}, postpone the bottom leaf and use both cuts
on the four vertices in the top row. The displayed choices have
$(x,y)=(1,3)$ and $(2,1)$. Both meet $(A,B)=(3,4)$. Attaching the
last unit without a cut makes the first choice fail and the second
succeed. If $d$ is kept, the cap of three forces $b$ to be cut.
The other cut must then be $a$ or $c$, leaving two units at the
root. Restoring $b$ joins those two to three more. The table
exhausts the six possibilities.

\begin{figure}[ht]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\newcommand{\wvertex}[3]{\put(#1,#2){\circle{17}}\put(#1,#2){\makebox(0,0){\small #3}}}
\newcommand{\tickcut}[1]{\put(#1,42){\line(0,1){10}}\put(\numexpr#1+3\relax,42){\line(0,1){10}}}
\newcommand{\skeleton}{%
  \put(22,47){\line(1,0){26}}\put(66,47){\line(1,0){26}}\put(110,47){\line(1,0){26}}
  \put(57,21){\line(0,1){17}}
  \wvertex{13}{47}{1}\wvertex{57}{47}{1}\wvertex{101}{47}{1}\wvertex{145}{47}{2}
  \wvertex{57}{12}{1}
  \put(57,63){\makebox(0,0){\scriptsize root}}
  \put(35,58){\makebox(0,0){\small $a$}}
  \put(79,58){\makebox(0,0){\small $b$}}
  \put(123,58){\makebox(0,0){\small $d$}}
  \put(47,29){\makebox(0,0){\small $c$}}}
\begin{picture}(158,73)
\skeleton\tickcut{33}\tickcut{77}
\put(111,13){\makebox(0,0){\small $(N,R)=(3,5)$}}
\end{picture}
\hspace{22pt}
\begin{picture}(158,73)
\skeleton\tickcut{77}\tickcut{121}
\put(111,13){\makebox(0,0){\small $(N,R)=(3,4)$}}
\end{picture}
\par\smallskip
\begin{tabular}{@{}lcccccc@{}}
\toprule
Cut set & $ab$ & $ac$ & $ad$ & $bc$ & $bd$ & $cd$\\
\midrule
$\score$ & $(3,5)$ & $(4,5)$ & $(3,5)$ & $(3,5)$ & $(3,4)$ & $(3,5)$\\
\bottomrule
\end{tabular}
\endgroup
\caption{Why open weight alone is insufficient. Circles give vertex weights
and double ticks mark cuts. Before adding edge $c$ the root on the
left weighs one, but losing $b$ can return three. The two cuts on
the right limit the return to one.}\label{fig:five}
\end{figure}

\clearpage
\subsection{The extension test}

Fix $A,B$ and an exact cut count on a given rooted subproblem.
A \emph{continuation} is a sequence of joins with other fully
specified rooted partitions of arbitrary nonnegative weights. The current tree may be the left or
right operand. All new choices of cut edges are specified, and each
join touches the partial tree only at its current root. The empty
continuation is allowed. A continuation accepts a row if it yields
a feasible partition. Counts are preserved under substitution of
equal-count rows.

The use of an attachment to distinguish states has precedents in
graph replacement, for example Jansen and Wulms~\cite{jw} for
Independent Set. Here the objects being compared are marked
solutions on a common tree. For a feasible row $p$, define its \emph{slack}
\[
 L_p=\min\{A-x_p,\ B-x_p-y_p\}.
\]
It is the extra weight the root can absorb without acquiring another
neighbour. Write $s_p=x_p+y_p$ as before.

\begin{theorem}[Exact replacement]\label{thm:substitution}
Let $q$ be a feasible row and $\mathcal P$ a set of feasible rows
at the same count. Every continuation accepting $q$ accepts some
member of $\mathcal P$ if and only if there is a single
$p\in\mathcal P$ with
\begin{equation}\label{eq:better}
 x_p\le x_q,\qquad L_p\ge L_q .
\end{equation}
One continuation on two additional vertices suffices to test
all proposed replacements for $q$ simultaneously.
\end{theorem}

\begin{proof}
Suppose \eqref{eq:better} holds. Join an operand with coordinates
$(z,t)$. Keeping the joining edge gives $p$ new load $x_p+z$ and
new slack
\[
  \min\{L_p-z,\ B-x_p-z-t\}.
\]
Cutting the edge while $p$ stays open leaves load $x_p$ and gives
slack $\min\{L_p,B-x_p-z\}$. In each case nonnegative slack is exactly
the new feasibility test, and the inequalities persist. When $p$
closes, the other root sees only $x_p$ as an additional neighbour.
Its new load is independent of $p$ and its slack cannot be smaller
than for $q$. Induction proves sufficiency.

For necessity take $u=L_q$. Attach weight $u$ to the root by an
uncut edge, and to that new vertex attach a leaf of weight $y_q$
by a cut edge. The new leaf fits since $y_q$ is zero or the weight of
a component already satisfying both caps. This continuation accepts
$q$. For it to accept $p$ one needs
\begin{equation}\label{eq:probe}
 x_p+u\le A,\qquad s_p+u\le B,\qquad x_p+u+y_q\le B.
\end{equation}
The first two inequalities force $L_p\ge u$. With $q$ in place of
$p$, either the first or the last inequality is tight by the
definition of $u$. Hence $x_p\le x_q$. The proposed family must
supply a member passing this very continuation. This also covers
zero weights and zero slack.
\end{proof}

\begin{corollary}\label{cor:minimal}
A smallest universal list of witnesses at a fixed count contains
one witness for each distinct nondominated pair $(x,-L)$.
\end{corollary}

\begin{proof}
Every pair in the finite set is weakly dominated by a nondominated
one. Conversely a nondominated pair can pass its own test only
through a representative with the same pair.
\end{proof}

The algorithm can keep extra rows. Root a path of three unit
vertices at one end. With one cut and $(A,B)=(3,4)$ the rows
$(x,y)=(1,2)$ and $(2,1)$ are incomparable in the coordinatewise
order. Both have $L=1$. By \eqref{eq:better} the first replaces the
second in every continuation, but the reverse fails.

\paragraph{Free exterior with a fixed internal count.}
The same two inequalities can be forced when exterior edges may be
chosen freely. If $y_q=0$, append weight $u$ with no extra cut.
Otherwise attach a leaf of weight $y_q$ directly to the root and
split $u$ among additional leaves, each of weight at most $y_q$.
Allow at most one exterior cut. Cutting the distinguished leaf works
for $q$. Any choice leaves at least $u$ extra weight attached.
Restoring the exterior cut, if any, attaches all $u+y_q$.
Thus \eqref{eq:probe} is necessary. A further question is whether a
solver can avoid keeping many representatives by \emph{moving} a
cut between the interior and exterior. We next allow exactly that.

%% file: necessity.tex
\section{Many witnesses even with free relocation}\label{sec:force}

We first give a counting bound that will also certify the irrigation
example. At any vertex chosen as root, call the subtrees hanging from
it \emph{branches}. Include the edge from the root when counting
cuts in a branch. Order branch weights $b_1\ge b_2\ge\cdots$,
padding by zeros, and put $S_i=\sum_{\ell=1}^i b_\ell$.

\begin{lemma}[Branch bound]\label{lem:branches}
For $j$ cuts let $f$ be the number of branches with at least two
cuts. If $u,v$ are the intact and worst restored weights of the
root component, then $2f\le j$ and
\begin{equation}\label{eq:branch}
 u\ge W-S_{j-f},\qquad
 v\ge W-S_{j-f}+
 \begin{cases}
 b_{f+1},&2f<j,\\
 0,&2f=j .
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
At most $j-f$ branches contain a cut. Only such branches can
contribute weight outside the root component. If $j=2f$ or
$b_{f+1}=0$, use $v\ge u$. Otherwise one of the first $f+1$
branches has at most one cut. If it has one, restore it. If it
has none and exactly $j-f$ branches have cuts, restore a cut in
a singly cut branch. Such a branch exists since $j-f>f$.
In all other cases with this branch untouched no restoration is
needed. We are left with at most $j-f-1$ affected branches, missing
one of the first $f+1$. As $j-f\ge f+1$, their total weight is
at most $S_{j-f}-b_{f+1}$.
\end{proof}

If the root alone weighs at least $b_1$, its component remains
largest in every scenario. All components away from it lie within
individual branches. Thus $(u,v)=\score$ in this case.

\begin{theorem}[Forcing internal score pairs]\label{thm:force}
For every integer $h\ge1$ there is a positive integer weighted tree
of height two on $6h+1$ vertices with the following properties.
At each $k=2h,\ldots,3h$ it has exactly $h+1$ efficient pairs.
For each of $h$ of these pairs, adding at most $3h$ leaves to its
root gives a feasible instance with $A=B=8h+4$ and budget at most
$k+1$. Every feasible solution uses exactly $k$ cuts in the original
tree and realizes that designated pair there. No cut location is prescribed.
\end{theorem}

\begin{proof}
Give the root weight $3h+2$ and attach $3h$ branches of two
vertices each. Their total weights are
\[
 b_i=\begin{cases}
       3h+2-3(i-1),&1\le i\le h,\\
       2,&h<i\le 3h .
     \end{cases}
\]
The top vertex of branch $i$ weighs one, its child $b_i-1$.
The root dominates all branches. For a fixed $k$ in the stated
range set
\[
 X=W-S_k=3h+2+6h-2k,\qquad M=8h+4.
\]
We will need bounds at other counts $j$ as well. If $f$ branches
are doubly cut, Lemma~\ref{lem:branches} implies
\begin{align}
 u+2j &\ge X+2k+2f, \label{eq:u}\\
 v+2j+f &\ge X+2k+3h+2\qquad(2f<j). \label{eq:v}
\end{align}
Indeed $S_m\le S_h+2(m-h)$ for every $m\ge0$, with equality
for $h\le m\le3h$. Use $m=j-f$ and $b_{f+1}\ge3h+2-3f$.

\smallskip
\noindent\emph{The efficient pairs.}
For $0\le d<h$ define
\begin{equation}\label{eq:layers}
 x_d=X+2d,\qquad y_d=3h+2-3d,\qquad
 s_d=x_d+y_d=X+3h+2-d.
\end{equation}
Set $x_h=X+2h$ and let $s_h=x_h+1$ for $k=2h$,
$s_h=x_h+2$ for $k>2h$. To attain $(x_d,s_d)$ for
$0\le d\le h$, cut the top edges of the $k-d$ heaviest branches
and both edges in the first $d$ of those branches. There are $k$
cuts. A doubly cut branch returns at most one unit to the root.
The largest singly cut branch returns $b_{d+1}$ when present.

At $j=k$ and $f<h$, inequalities \eqref{eq:u} and \eqref{eq:v}
give the two lower bounds $x_f,s_f$. They also do so at $f=h$
and $k>2h$. For $f=h$ and $k=2h$ use $v\ge u+1$, since at
least one cut exists and weights are positive integers. If $f>h$,
then $u\ge x_h+2$ and the last pair dominates. The $x_d$ increase
strictly while the $s_d$ decrease strictly, including the last
step. This proves the claimed frontier. All pairs fit both caps $M$
since $s_0\le M$.

\smallskip
\noindent\emph{Forcing a specified pair.}
Choose $d<h$ and abbreviate $x=x_d$, $y=y_d$, $s=s_d$.
Add
\[
 t=M-s=2(k-2h)+d
\]
unit leaves and one distinguished leaf of weight $y$ at the root.
Here $0\le t\le3h-1$. Use the above internal witness and cut the
distinguished edge. The new global scores are $(M-y,M)$ since
the intact root has gained $t$ and either kind of restoration adds
at most $y$.

Consider any feasible placement with $j$ cuts inside the original
tree and $r$ on the added edges, $j+r\le k+1$. Let $u,v,f$ refer
only to its internal placement.

If $r=0$, all $t+y=M-x$ added weight stays attached even during an
internal restoration, so $v\le x$. For $f>h$, \eqref{eq:u} gives
$u\ge X+2h>x$. For $f\le h$ with $2f<j$, \eqref{eq:v} gives
$v\ge X+3h-f\ge X+2h>x$. In the remaining case $j=2f$ with
$f\le h$, \eqref{eq:u} gives $u\ge X+2k-2f\ge X+2h>x$.
Each contradicts $v\le x$.

If $r>0$, set $a=k-j\ge r-1\ge0$. Restore the distinguished
edge if cut, and a cut unit edge otherwise. At least
$t+y-(r-1)$ extra weight then stays at the root. During an internal
restoration at least $t-(r-1)$ extra weight stays there, because
at most $y+r-1$ is detached. Thus
\[
 u\le x+r-1\le x+a,\qquad v\le s+r-1\le s+a.
\]
By \eqref{eq:u}, $2f+a\le2d<k$, so $2f<j$.
By \eqref{eq:v}, $f\ge d+a$. These inequalities force $a=0$
and $f=d$, hence $j=k$ and $r=1$. Equality in the internal lower
bounds gives $u=x$ and $v=s$. If only a unit edge were cut outside,
an internal restoration would expose $v+t+y-1=M+y-1>M$ since
$y\ge5$. The distinguished edge is therefore forced too.
\end{proof}

The forced pair can have several witnesses. For $h=1$, $k=2$ and
$d=0$, cut the distinguished edge and the tops of the weight-five
branch and either weight-two branch. Both choices give $(7,12)$
inside the original tree.

A list prepared before seeing the exterior must therefore include
at least one actual internal partition for each forced pair if it
is to answer every completion by selection. This means at least
$h$ partitions per layer and $h(h+1)$ across the stated layers,
even for $A=B$. Implicit representations and recomputation are
outside this argument. It gives no general time or space lower
bound and need not match Theorem~\ref{thm:support}.

%% file: example.tex
\clearpage
\section{An irrigation example and its limits}\label{sec:water}

Rajeswaran et al.~\cite[pp.~5--7]{raj} use flow balances to narrow a
leak search in stages. Here the meters are fixed. We first use
individual branch tests, then combine signed readings on the same
network. A lower bound in the first model can fail in the second.

\subsection{When a branch gives a bit}

Assume one independently reported excess of size $\Delta\ge d>0$
at a demand point in a fixed time interval. Flow and demand here
use the same units, for instance their mean rates over that interval.
For a region $C$ without an unmeasured supply, subtract the expected
balance from the observed signed boundary inflow. Internal flows
cancel in the sum of the nodal continuity equations
\cite[\S12.1]{epa}. The residual has the form
\begin{equation}\label{eq:resid}
 Z_C=\Delta\,\mathbf{1}_{\{v\in C\}}+e_C,\qquad
 |e_C|\le h_C=\sum_{i\in C}u_i+\sum_{a\in\partial C}\eta_a+\sigma_C .
\end{equation}
Here $u_i$ bounds ordinary demand deviations, $\eta_a$ bounds
measurement and reference errors, and $\sigma_C$ bounds unaccounted
storage and other changes. These are simultaneous absolute bounds.
The two possible intervals are disjoint if $d>2h_C$. This is
necessary as well for a uniform scalar test when both full error
intervals and the smallest excess are possible. They touch at equality.

A single meter suffices for this test on a source-free branch
with one boundary edge. Loops inside it do not affect the balance.
One can exclude unreliable tests before building the tree.
An arbitrary pipe on a loop generally carries only part of the change.
Even perfect instruments cannot resolve every ordinary schedule.
If the ordinary vector can be either $(1,0)$ or $(0,1)$, a unit
event at the other point gives the same realized demand $(1,1)$.
A second simultaneous event, an unknown wrong reading, or a leak
along a pipe need not obey the single-vertex model.

\subsection{The branch certificate for Balerma}\label{sec:case}

Reca and Mart\'inez~\cite[\S3.3]{reca} describe an academic
irrigation network with 443 hydrant nodes and four supplies.
Di Menna et al.~\cite[\S3.3]{dm} study pressure sensor placement
there. For flow tests we use the static KIOS input~\cite{kios}. Of its
443 junctions, 442 have positive base demand, each 5.55 litres per
second before a common multiplier of 0.45. They receive unit weights.
The remaining junction and the four reservoirs receive weight zero.
The connected graph has 454 pipes and cycle rank $454-447+1=8$.

Join a virtual vertex to each supply by an unmeasured edge.
A physical bridge of this augmented graph separates a source-free
side from all supplies. Of the 308 bridges before augmentation,
16 have supplies on both sides. Each of the remaining 292 cuts
off positive weight. Contract all other edges for the individual
tests. The resulting tree has 293 vertices and the supply block
weighs 120. Reachability from all four supplies after each single
physical edge deletion independently gives the same tests.

At this root the 11 heaviest of 68 branches have weights
\[
 64,\ 58,\ 17,\ 11,\ 10,\ 9,\ 6,\ 6,\ 6,\ 6,\ 5.
\]
Assume every retained branch gives an accurate bit.
The two largest have immediate child subtrees of weights $(63)$
and $(54,3)$, respectively. Since $120>64$, the root determines
both scores. Table~\ref{tab:front} gives the complete efficient
sets and two simple searches. Counts are points to inspect in the
worst case. They measure neither area nor water lost.

\begin{table}[ht]
\centering
\caption{Individual branch tests on the 442 positive demand points.
Each pair gives the intact and one-loss maxima in that order.
Greedy minimizes $(R,N)$ at each addition. The last column allows
one best strictly improving exchange, retaining the design if none
exists.}\label{tab:front}
\begin{tabular}{@{}rllr@{}}
\toprule
Meters & All efficient pairs & Greedy & After exchange\\
\midrule
3  & $(303,367)$              & $(320,378)$ & $(303,367)$\\
5  & $(282,346),\ (303,320)$  & $(303,320)$ & $(303,320)$\\
10 & $(249,313),\ (261,278)$  & $(267,278)$ & $(261,278)$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Certificate by inspection.}
At ten cuts Lemma~\ref{lem:branches} gives, for $f=0,\ldots,5$,
\[
\begin{gathered}
 (249,313),\quad (255,313),\quad (261,278),\\
 (267,278),\quad (273,283),\quad (282,282).
\end{gathered}
\]
Cut the ten heaviest branches at their tops to attain the first pair.
For the third take the eight heaviest and split off $63,54$ inside
the first two. The root weighs $442-181=261$. Those two branches
can now return only one and four, so the largest return is 17.
These witnesses dominate all six bounds. At nine cuts the bounds
on $R$ are $319,319,284,284,292$. Taking the seven largest branches
and the same two internal cuts attains 284. Thus the minimum
for caps $(261,278)$ is ten meters in this model. For three and five cuts,
the tight pairs use $f=0$ in both cases and also $f=2$ at five.
At two cuts the bound allows $R=378$. Two separate branches guarantee
at most 58 detached. In a single branch restore its top cut if
present or either cut otherwise. At most 63 stay detached.
Cutting above the 64-point branch and its 63-point child attains $R=379$.

Two levels suffice to optimize the root scores. For $m>0$ cuts in
a branch take its top and the $m-1$ heaviest immediate child
subtrees, or all if fewer exist. The whole branch detaches normally
and the selected subtrees stay detached after any loss. To bound any
alternative, restore its top cut if present, or any of its cuts
otherwise. The remaining $m-1$ cuts touch at most $m-1$ child
subtrees. Spare cuts may be placed arbitrarily.

\paragraph{What a simple search achieves.}
Greedy selects subtrees of weights $64,63,58,54,17$ in that order.
The second and fourth cuts are internal. Taking the 11-point branch
next gives $(292,309)$. Inside the 17-point branch a subtree of
weight $c$ gives \mbox{$(303,303+\max\{4,17-c\})$}. Three choices
attain the best pair $(303,307)$, one each at $c=13,15,16$. Next come
$11,10,9$ and one of four six-point branches. All $3\cdot4=12$ sets
give $(267,278)$. Swapping the internal cut in the 17-point branch
for the top cut of a second six-point branch gives $(261,278)$.

Our adaptation of Soldevila et al.~\cite[Algorithm 1]{sol} also
reaches $(261,278)$. Floating search considers all positions and
ties. After each addition, try deleting a meter while more than
two remain. Accept a best deletion only for a strict improvement
in $(R,N)$ at the preceding size. Update that record and discard
the larger one. No single exchange from
$(249,313)$ strictly improves $(R,N)$.

For a separate count keep every row indexed by cut count, weight
$D$ detached from the root and largest adjacent weight $y$.
A kept join adds detached weights and takes the larger $y$.
Cutting off a subtree of weight $S$ with detached weight $D'$
gives $(D+S,\max\{y,S-D'\})$. Multiply counts across independent
choices and add over disjoint cases. At the root the scores are
$(442-D,442-D+y)$. Counts sum to $\binom{292}{k}$ through $k=10$.
Exactly 126 of the 1,344 ten-edge sets attaining $R=278$ also attain
$N=261$. This count uses small integers.

\subsection{Combining readings changes the answer}\label{sec:joint}

Keep all pipes, all supplies and the virtual links. Allow arbitrary
signed increments subject only to continuity, with free changes in
supply. Use exact meter readings and first assume known ordinary
demand. Delete the measured edges for inference. Every component
away from the virtual vertex has a known net increment by summing
its observed boundary flows. This identifies the event component,
including the supply component by exclusion. Conversely, moving
the event within a component can be offset by sending its increment
along an unobserved path. More generally, route residual imbalances
along a spanning tree of each component, absorbing the remaining
imbalance at the virtual vertex. This realizes any demand changes
consistent with the observed component totals. The assertion is
about continuity alone. Head-loss equations may restrict the flows.

Table~\ref{tab:contacts} gives two existence witnesses. Deleting a
reading restores its edge for inference. Two components then merge
if the endpoints differ, even if another measured edge also joins
them. For example, in the first row, losing either of the
two contacts between 190 and 88 permits those two blocks to merge.
Hence the worst load is 278. In the second row, the largest merger
has weight $190+71=261$. A ten-meter lower bound does not
extend to this observation model.

\begin{table}[ht]
\centering
\caption{Quotient multigraphs of two joint designs. A number names
a block by its distinct intact mass. The supply block is 190.
Repeated edges denote separate readings. The scores use exact
ordinary demand.}\label{tab:contacts}
\begin{tabular}{@{}rlr@{}}
\toprule
Meters & Measured contacts & $\score$\\
\midrule
6 & $190$ to $42,58,64,88,88$ and $42$ to $88$ & $(190,278)$\\
7 & $190$ to $42,58,64,71,71$ and $71$ to $42,17$ & $(190,261)$\\
\bottomrule
\end{tabular}
\end{table}

To locate the contacts in Table~\ref{tab:contacts}, run the third
command in Section~\ref{sec:checks} on the cited input. It lists the
pipe identifiers and checks that each loss joins exactly the two
labelled blocks at the endpoints of that pipe.

For a stress test, fix an excess of one nominal withdrawal and
allow an independent ordinary deviation of at most $\epsilon$
in these units at each positive point. A non-supply block of
size $m$ has residual interval $[-m\epsilon,m\epsilon]$ translated
by one if it contains the event. When $2m\epsilon<1$ the block is
resolved by its balance. Otherwise it can share residual $1/2$
under either hypothesis. Set that value in every such unresolved
block and zero in all other non-supply blocks. The routing argument
gives the same meter vector for any event in their union or the
supply block. Thus the exact maximum list is the larger of the
largest resolved mass (zero if absent) and the supply mass plus all
unresolved masses. Apply this rule to each loss separately.

At $\epsilon=0.004$, restoring the $42$--$88$ contact gives a
non-supply mass 130 in the six-meter example. The worst list becomes
$190+130=320$. For the seven-meter example the largest non-supply
mass under any one loss is 113, so its score stays $(190,261)$.
These are witnesses, with no minimality assertion for the joint
model. The caps were chosen from the branch optimum. Neither the
caps nor the assumed error bound are field estimates.

Deployment would require synchronized readings, an independent
alarm, verified supply and valve states, calibrated meter and
baseline errors, and bounds on pressure response, storage and
concurrent demand. A shared meter error enters two balances with
opposite signs. The benchmark gives no measured detection rate,
inspection time or water savings.

%% file: checks.tex
\clearpage
\section{Reproducibility and scope}\label{sec:checks}

The general proofs require no network file. See \texttt{anc/index.json}
for the checks. Run from the extracted root with CPython 3.11,
standard library and assertions enabled.
\begin{quote}\small\ttfamily
python3 -E -B anc/verify.py -{}-quick\\
python3 -E -B anc/verify.py\\
python3 -E -B anc/verify.py -{}-witnesses Balerma.inp\\
python3 -E -B anc/verify.py -{}-input Balerma.inp
\end{quote}
The first command checks small examples and certificate arithmetic.
The second adds synthetic tests. Neither verifies the network.
The last two require the separate input~\cite{kios}, checked against
the byte count, Git object and SHA-256 in the index.

The third command prints pipe identifiers for the branch and joint
designs and traces each joint loss. It checks all 454 source-reachability
sets against tree descendants, compares the actual greedy sets, and
checks the candidate groups under all 13,440 losses of the 1,344 tied
designs. The fourth runs the full suite, including these checks,
and compares outputs with the archived logs.

\paragraph{Finite checks.}
The code uses witness masks of up to $n$ bits in place of the
pointers in Theorem~\ref{thm:time}. On 3,102 weighted trees, signature
classes and components agreed in membership and weight for 161,981
placements and separately for each of 592,753 identified losses.
We tested all rooted unlabelled shapes through order nine, with all
assignments from $\{0,1,3\}$ through order five and unit weights
above, plus seeded cases. Other checks used large integers and rationals.
For Theorem~\ref{thm:force} at $h=1,2$ we tested all 135,245
placements within the respective augmented budgets.

\paragraph{Formal checks.}
In Lean 4.8.0, \texttt{Support.lean} models naturally weighted trees
by binary attachments and restores at most one marked edge.
Its theorems \texttt{solves}, \texttt{support} and \texttt{uniqueAtY}
verify the reduced feasibility relation and common-support bound.
In \texttt{Context.lean}, \texttt{contextIff} and \texttt{representatives}
verify replacement for marked continuations. The verification of
\texttt{forcedAllocation} assumes the counting inequalities of
Theorem~\ref{thm:force}. Their derivation and the construction remain
ordinary proofs. Graph encoding, complexity, Python and the physical
model remain outside Lean. The index identifies the two local files
by digest. They are separate from the archive.

\section*{Contributions and use of AI}
The brief specified the application, loss criterion and comparison.
An earlier computation suggested the row coordinates. OpenAI Codex
(GPT-6) developed the proofs, searched the literature, wrote the
text and programs, and ran the numerical and Lean checks.
ChatGPT Pro reviewed two earlier drafts, suggested the three-vertex
example and ran checks that need no external data. It did not
receive the network file or run Lean. The text is primarily AI-generated.
No human mathematical review or field validation is reported.

%% file: main.bbl
\begin{thebibliography}{99}
\setlength{\itemsep}{7pt plus 0.5pt}

\bibitem{abbas}
W.~Abbas, L.~Sela Perelman, S.~Amin and X.~Koutsoukos.
Resilient sensor placement for fault localization in water
distribution networks. In \emph{ICCPS}, 165--174, 2017.
\doi{10.1145/3055004.3055020}.

\bibitem{abp}
E.~Agasi, R.~I.~Becker and Y.~Perl.
A shifting algorithm for constrained min-max partition on trees.
\emph{Discrete Applied Mathematics} 45(1), 1--28, 1993.
\doi{10.1016/0166-218X(93)90137-D}.

\bibitem{bp83}
R.~I.~Becker and Y.~Perl.
Shifting algorithms for tree partitioning with general weighting
functions. \emph{Journal of Algorithms} 4(2), 101--120, 1983.
\doi{10.1016/0196-6774(83)90039-1}.

\bibitem{bp95}
R.~I.~Becker and Y.~Perl.
The shifting algorithm technique for the partitioning of trees.
\emph{Discrete Applied Mathematics} 62(1--3), 15--34, 1995.
\doi{10.1016/0166-218X(94)00143-2}.

\bibitem{bsp}
R.~I.~Becker, S.~R.~Schach and Y.~Perl.
A shifting algorithm for min-max tree partitioning.
\emph{Journal of the ACM} 29(1), 58--67, 1982.
\doi{10.1145/322290.322294}.

\bibitem{bel}
R.~Belmonte, T.~Hanaka, I.~Katsikarelis, M.~Lampis, H.~Ono
and Y.~Otachi. Parameterized complexity of Safe Set.
\href{https://arxiv.org/abs/1901.09434v2}{arXiv:1901.09434v2}, 2019.

\bibitem{blm}
P.~Bertolazzi, M.~Lucertini and A.~Marchetti Spaccamela.
\href{https://www.numdam.org/item/ITA_1982__16_3_255_0/}{Analysis
of a class of graph partitioning problems}.
\emph{RAIRO. Informatique th\'eorique} 16(3), 255--261, 1982.

\bibitem{bs}
M.~Buchin and L.~Selbach.
Partitioning algorithms for weighted trees and cactus graphs.
\href{https://arxiv.org/abs/2001.00204v3}{arXiv:2001.00204v3}, 2022.

\bibitem{dm}
F.~Di Menna, M.~Maio, G.~Diglio, N.~Fontana and G.~Marini.
Optimal sensor placement in water distribution networks: an
integrated approach for leak detection and network monitoring.
\emph{Environmental and Earth Sciences Proceedings} 44(1),
article 44, 2026. \doi{10.3390/eesp2026044044}.

\bibitem{er}
S.~Ehard and D.~Rautenbach. Approximating connected safe sets
in weighted trees. Preprint
\href{https://arxiv.org/abs/1711.11412v2}{arXiv:1711.11412v2}, 2017.

\bibitem{ito}
T.~Ito, T.~Uno, X.~Zhou and T.~Nishizeki.
Partitioning a weighted tree to subtrees of almost uniform size.
In \emph{Algorithms and Computation} (ISAAC), LNCS 5369, 196--207, 2008.
\doi{10.1007/978-3-540-92182-0_20}.

\bibitem{jw}
B.~M.~P. Jansen and J.~J.~H.~M. Wulms.
Lower bounds for protrusion replacement by counting equivalence
classes. In \emph{IPEC 2016}, LIPIcs 63, article 17, 2017.
\doi{10.4230/LIPIcs.IPEC.2016.17}.

\bibitem{jk}
D.~Jung and J.~H.~Kim.
Robust meter network for water distribution pipe burst detection.
\emph{Water} 9(11), article 820, 2017.
\doi{10.3390/w9110820}.

\newpage
\bibitem{kios}
KIOS-Research.
\emph{EPANET-Benchmarks}.
\href{https://github.com/KIOS-Research/EPANET-Benchmarks/blob/master/asce-tf-wdst/Balerma/Balerma.inp}{Balerma, ASCE benchmark input}.
Static file accessed 17 December 2026. Exact version in
\texttt{anc/index.json}.

\bibitem{kk}
A.~Kov\'acs and T.~Kis. Partitioning of trees for minimizing
height and cardinality. \emph{Information Processing Letters}
89(4), 181--185, 2004. \doi{10.1016/j.ipl.2003.11.004}.

\bibitem{km}
S.~Kundu and J.~Misra. A linear tree partitioning algorithm.
\emph{SIAM Journal on Computing} 6(1), 151--154, 1977.
\doi{10.1137/0206012}.

\bibitem{mamada}
S.~Mamada, T.~Uno, K.~Makino and S.~Fujishige.
A tree partitioning problem arising from an evacuation problem
in tree dynamic networks. \emph{Journal of the Operations Research
Society of Japan} 48(3), 196--206, 2005.
\doi{10.15807/jorsj.48.196}.

\bibitem{meg}
N.~Megiddo. Combinatorial optimization with rational objective
functions. \emph{Mathematics of Operations Research} 4(4),
414--424, 1979. \doi{10.1287/moor.4.4.414}.

\bibitem{ps}
Y.~Perl and M.~Snir. Circuit partitioning with size and connection
constraints. \emph{Networks} 13(3), 365--375, 1983.
\doi{10.1002/net.3230130305}.

\bibitem{raj}
Aravind Rajeswaran, Sridharakumar Narasimhan and Shankar Narasimhan.
A graph partitioning algorithm for leak detection in water distribution networks.
\href{https://arxiv.org/abs/1606.01754v1}{arXiv:1606.01754v1}, 2016.

\bibitem{reca}
J.~Reca and J.~Mart\'inez. Genetic algorithms for the design of
looped irrigation water distribution networks.
\emph{Water Resources Research} 42, W05416, 2006.
\doi{10.1029/2005WR004383}.

\bibitem{sg}
C.~Saule and R.~Giegerich. Pareto optimization in algebraic
dynamic programming. \emph{Algorithms for Molecular Biology}
10, article 22, 2015. \doi{10.1186/s13015-015-0051-7}.

\bibitem{sh}
A.~M.~Shiddiqi, R.~Cardell-Oliver and A.~Datta.
An advanced sensor placement strategy for small leaks quantification
using lean graphs. \emph{Water} 12(12), 3439, 2020.
\doi{10.3390/w12123439}.

\bibitem{sol}
A.~Soldevila, J.~Blesa, S.~Tornil-Sin, R.~M.~Fernandez-Canti
and V.~Puig. Incremental upgrading sensor placement methodology:
application to the leak localization in water networks.
\emph{Computers \& Chemical Engineering} 158, 107642, 2022.
\doi{10.1016/j.compchemeng.2021.107642}.

\bibitem{wood}
A.~J.~Wood, J.~Enright, A.~R.~Sanchez, E.~Colman and R.~R.~Kao.
Improving wastewater-based epidemiology through strategic placement of
samplers. \href{https://arxiv.org/abs/2506.14331v1}{arXiv:2506.14331v1}, 2025.

\bibitem{epa}
U.S. Environmental Protection Agency.
\emph{EPANET 2.2 User Manual}, 2020.
\href{https://usepa.github.io/EPANET2.2/12_analysis_algorithms.html}{Section 12.1, hydraulic analysis},
equations (12.3)--(12.4).
\end{thebibliography}
